\documentclass[11pt,a4paper]{article}
\usepackage[inner=25mm,outer=25mm,top=24mm,bottom=25mm,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,microtype,xcolor,fancyhdr,tikz,array}
\usepackage{hyperref}
\definecolor{ink}{RGB}{20,57,79}
\definecolor{link}{RGB}{12,82,104}
\definecolor{warm}{RGB}{162,67,25}
\hypersetup{colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link,
pdftitle={Equatorial reflection and rearrangements of degree-two Rossby–Haurwitz waves},pdfauthor={},pdfsubject={Orbital classification from absolute vorticity distributions}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{cor}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\ii}{\mathrm i}
\newcommand{\sect}[1]{\section{\texorpdfstring{\color{ink}}{}#1}}
\newcommand{\code}[1]{\texttt{\small #1}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\newcommand{\tr}{\operatorname{tr}}

\newcommand{\OO}{\mathrm O}

\newcommand{\HH}{\mathcal H}
\newcommand{\RR}{\mathcal R}
\newcommand{\EE}{\mathbb E}
\newcommand{\av}[1]{\langle #1\rangle}
\newcommand{\divs}{\operatorname{div}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink} Equatorial reflection and rearrangements\\[3pt] of degree-two Rossby--Haurwitz waves\par}
\end{center}
\begin{abstract}
For each nonzero $\alpha$, the rearrangement conjecture in Remark 6.3
of Cao, Wang and Zuo fails for exactly one pair of polar orbits of
degree-two Rossby–Haurwitz waves. Their representatives are mirror
images of each other. Reflection $R$ across the equator acts on
absolute vorticity by $Sf=-f\circ R$. The conjecture allows only
unsigned composition by orthogonal maps fixing both poles. For a fixed linear
term $\alpha z$, these maps and $S$ relate every pair of states with
the same distribution. The signed step preserves a distribution
exactly when it is symmetric about zero. Moments through order nine
suffice for the classification, and order eight does not.
\end{abstract}

\sect{The missing reflection}

Let $x=(x_1,x_2,z)\in S^2$ and let $\EE_2$ denote the real spherical
harmonics of degree two. For fixed $\alpha\ne0$ consider the absolute
vorticities $f\in\mathcal A_\alpha=\alpha z+\EE_2$.
The known equatorial symmetry of the rotating Euler equation
\cite[\S3.2]{bp}, \cite[Theorem 1]{cp} acts as
\begin{equation}\label{signed}
 Rx=(x_1,x_2,-z),\qquad (Sf)(x)=-f(Rx).
\end{equation}
The sign matters. The mirror image has the reflected velocity field
and the sign-reversed reflected vorticity. The polar orbit
in \cite[(2.13)--(2.16)]{cwz} is defined by ordinary composition,
\[
 \HH_f=\{f\circ L:L\in\OO(3),\ Le_3=e_3\}.
\]
The allowed $L$ include meridional reflections and fix both poles.
With $\sigma$ denoting surface area, write
\[
 \RR_f=\{g:\sigma\{g>u\}=\sigma\{f>u\}\text{ for every }u\in\R\}
\]
for the measurable rearrangements of $f$. Cao, Wang and Zuo
\cite[Remark 6.3]{cwz} conjecture $\RR_f\cap\mathcal A_\alpha=\HH_f$
for $f=\alpha z+Y$ with $Y\ne0$. The exact replacement is as follows.

\begin{theorem}[Signed classification]\label{signedthm}
For every $f\in\mathcal A_\alpha$ with $\alpha\ne0$,
\begin{equation}\label{eqsigned}
 \RR_f\cap\mathcal A_\alpha=
 \begin{cases}
  \HH_f\cup\HH_{Sf} & -f\in\RR_f,\\
  \HH_f & -f\notin\RR_f.
 \end{cases}
\end{equation}
\end{theorem}
Set
\begin{equation}\label{W}
 W=\tfrac12(3z^2-1)+\sqrt2\,(x_1^2-x_2^2),\qquad F_\pm=z\pm W .
\end{equation}
For each nonzero $\alpha$ the original equality fails for exactly
one pair of orbits, those of $\alpha F_+$ and $\alpha F_-$. They
are mirror images of each other. Theorem~\ref{main} gives the details.

Without symmetry of the distribution, the enlarged orbit is too
large. For example $f=z+3z^2-1$ has third moment $44/35$ under
$\dd z/2$. The third moment of $Sf$ is $-44/35$.

\newpage
\sect{Exactly when a second orbit occurs}

In latitude and longitude $(\theta,\varphi)$ we have $z=\sin\theta$.
The polar action takes $\varphi$ to $\pm\varphi+\beta$ while preserving
$\theta$. It commutes with $S$ since every $L$ fixing $e_3$ leaves
$e_3^\perp$ invariant. Moreover $S(Sf)=f$ and $S$ preserves $\mathcal A_\alpha$.
Indeed, writing the harmonic $Y$ in the coordinates of \cite[(6.1)]{cwz},
\[
 Y=a(3z^2-1)+2bx_1z+2cx_2z+d(x_1^2-x_2^2)+2ex_1x_2 ,
\]
the signed reflection fixes the term $\alpha z$ and acts on the
remaining coefficients by
\[
 (a,b,c,d,e)\longmapsto(-a,b,c,-d,-e).
\]
In particular the enlarged orbit of $f$ is exactly $\HH_f\cup\HH_{Sf}$.
For the pair in \eqref{W}, $W\circ R=W$, so $F_-=SF_+$ exactly. A half-turn $Q$ around
the polar axis also fixes $W$, and $QR=-I$. Consequently
\begin{equation}\label{twoways}
 F_-(x)=-F_+(Rx)=-F_+(-x).
\end{equation}
The first identity requires no compensating rotation. Either identity
relates the two laws by a sign. Their equality requires a further fact,
the symmetry of the law of $F_+$, proved in Section~3. The known
symmetry of the equation explains how to pass between the two
profiles. The remaining issue is to exclude all other pairs of
distinct polar orbits with the same law.

\begin{theorem}\label{main}
Fix $\alpha\ne0$ and $f\in\mathcal A_\alpha$. With $U_\pm=\HH_{\alpha F_\pm}$,
\[
 \RR_f\cap\mathcal A_\alpha=
 \begin{cases}
 U_+\mathbin{\dot\cup}U_- & f\in U_+\cup U_-,\\
 \HH_f & \text{otherwise}.
 \end{cases}
\]
No element of $\OO(3)$ takes $F_+$ to $F_-$ by unsigned composition.
For two states in this affine space equality of the moments of orders
$2,\ldots,9$ is equivalent to equality of distributions. Equality through
order eight is insufficient.
\end{theorem}

\begin{proof}[Deduction of Theorem~\ref{signedthm} from Theorem~\ref{main}]
The involution $S$ exchanges $U_+$ and $U_-$ by \eqref{twoways} and
commutation with polar maps. Every rearrangement in the affine family
therefore belongs to $\HH_f\cup\HH_{Sf}$. Since $R$ preserves area,
$Sf$ has the law of $-f$. The whole second orbit qualifies precisely
when this law equals that of $f$. This proves \eqref{eqsigned}.
\end{proof}

\noindent\textbf{Relation to stability.}
The counterexample concerns the stronger conjecture in
\cite[Remark 6.3]{cwz}. The orbital stability theorem
\cite[Theorem 2.1]{cwz} is unaffected.
Constantin and Germain \cite{cg} identified degree-two waves as a limiting
case for rigidity and stability. Cao, Wang and Zuo \cite[Proposition 6.2]{cwz}
use moments of orders two through seven to obtain isolation. The two
orbits here are disjoint compact sets, hence remain separated in each
$L^p$ metric. This is consistent with that isolation and the quantitative
local estimates of Delgadino and Melzi \cite{dm}. It gives no trajectory
joining the representatives. For $\alpha=0$ the full orthogonal orbit
is described in \cite[\S7]{cwz}. The structure of
$(\zeta+\EE_2)\cap\RR_\zeta$ for general $\zeta$, raised in
\cite[Remark 2.4]{cw}, remains outside our argument.

\newpage
\sect{A distribution shared by two orbits}
For the classification we divide by $\alpha$. Equality of the pushforwards
of $\sigma$ is preserved in both directions even when $\alpha<0$.
Write $\av{h}=(4\pi)^{-1}\int h\dd\sigma$, $c=\sqrt2(x_1^2-x_2^2)$
and $F=F_+$. All gradients and divergences in this section are intrinsic.
\begin{lemma}\label{rec}
For $m\ge2$,
\begin{equation}\label{eqrec}
 (4m^2-1)\av{F^m}=16(m-1)^2\av{F^{m-2}}.
\end{equation}
The same identity holds for $G=2(x_1^2-x_2^2)$.
\end{lemma}
\begin{proof}
Projecting ambient gradients to the tangent plane gives
\[
 |\nabla z|^2=1-z^2,\quad \nabla z\cdot\nabla c=-2zc,\quad
 |\nabla c|^2=8(1-z^2)-4c^2.
\]
Also $\Delta z=-2z$ and $\Delta c=-6c$. Define $V_i=H_i\nabla z+K_i\nabla c$ by
\begin{align*}
 H_1&=-\tfrac92 z^3-\tfrac{15}2 z^2-3zc+\tfrac12z-5c-\tfrac92,
 & K_1&=\tfrac32(1-z^2)-c,\\
 H_0&=-\tfrac32(1+z), & K_0&=-\tfrac12 .
\end{align*}
The chain rule now gives three polynomial identities,
\begin{equation}\label{cert}
 \begin{aligned}
 \nabla F\cdot V_1&=4F(F^2-4),\\
 \divs V_1+\nabla F\cdot V_0&=12F^2-16,\qquad
 \divs V_0=3F.
 \end{aligned}
\end{equation}
For example, the last expression expands to
$-\tfrac32(1-z^2)+3z(1+z)+3c$.
Taking the divergence of $F^{m-1}V_0+(m-1)F^{m-2}V_1$ yields
\[
 3F^m+(m-1)F^{m-2}(12F^2-16)
       +4(m-1)(m-2)F^{m-2}(F^2-4).
\]
Its integral vanishes, proving \eqref{eqrec}. For $G=2d$, $d=x_1^2-x_2^2$,
use $V_1=8z\nabla z-4d\nabla d$ and $V_0=-\nabla d$.
Substitution gives \eqref{cert} with $F$ replaced by $G$.
\end{proof}

All three functions $F_+,F_-,G$ have mean zero. The recurrence forces all
odd moments of $F_+$ and $G$ to vanish and gives identical even moments.
By \eqref{twoways}, these conclusions hold for $F_-$ as well.
All three laws have a common compact containing their supports, so polynomial
approximation of continuous functions gives equality of the laws.

As a check, iteration yields the common even moments
\[
 \av{F^{2k}}=\frac{16^k((2k)!)^2\binom{2k}{k}}{(4k+1)!}\qquad(k\ge0).
\]
The ratio of consecutive terms is $16(2k-1)^2/(16k^2-1)$.

The level $2$ separates the orbits. Indeed,
\[
 2-F_+=(1-z)\big[(\tfrac52-\sqrt2)+(\tfrac32-\sqrt2)z\big]+2\sqrt2\,x_2^2 .
\]
The bracket is at least one, so only the north pole attains $2$.
In contrast, $F_-$ takes that value at both
$(0,\pm\sqrt{12\sqrt2-16},3-2\sqrt2)$.
An orthogonal map cannot identify two distinct points.
Thus the original unsigned conjecture fails.

\newpage
\sect{Computing the moments in four variables}
Write $f=z+x^{\mathsf T}Ax$, where $A$ is symmetric and trace free.
In the coordinates of \cite[(6.1)]{cwz} the matrix and four invariants are
\begin{equation}\label{mat}
 A=\begin{pmatrix}-a+d&e&b\\e&-a-d&c\\b&c&2a\end{pmatrix},
 \quad
 \begin{aligned}
 p&=\tr A^2,& q&=\tr A^3,\\
 r&=e_3^{\mathsf T}Ae_3,&s&=e_3^{\mathsf T}A^2e_3.
 \end{aligned}
\end{equation}
Here $c$ is once again a coefficient. Put
$D(u)=1-pu^2/2-qu^3/3$ and $B(u)=1+ru+(s-p/2)u^2$.
We record a compact coefficient formula to make the elimination reproducible.

\begin{lemma}\label{mom}
For $m\ge0$, the normalized moment $M_m=\av{f^m}$ is
\begin{equation}\label{coef}
 M_m=2^m m!\sum_{j=0}^{\lfloor m/2\rfloor}
 \frac{[u^{m-2j}]\, B(u)^j D(u)^{-j-1/2}}
      {8^j j!\,(2m-2j+1)!!}.
\end{equation}
\end{lemma}
\begin{proof}
For a standard Gaussian $Z$ in $\R^3$, completing the square gives, near the origin,
\[
 \mathbb E\exp\{u Z^{\mathsf T}AZ/2+v Z_3\}
   =D(u)^{-1/2}\exp\!\left(\frac{v^2 B(u)}{2D(u)}\right).
\]
Indeed $\det(I-uA)=D(u)$, by the trace condition, and the $(3,3)$
cofactor is $B(u)$. The direction $Z/|Z|$ is uniform and independent
of the radius, whose moment of order $2h$ equals $(2h+1)!!$.
In the binomial expansion of $f^m$, choose $2j$ linear factors.
The resulting term has degree $2m-2j$ in $x$.
Extract $[u^{m-2j}v^{2j}]$ in the Gaussian identity, multiply by
$2^{m-2j}(m-2j)!(2j)!\binom m{2j}$, and divide by the radial moment.
Odd numbers of linear factors integrate to zero by parity. This gives
\eqref{coef}.
\end{proof}

In particular the first three informative moments are
\begin{align}
 M_2&=\tfrac13+\tfrac{2}{15}p,
 &M_3&=\tfrac25r+\tfrac8{105}q,\label{first}\\
 M_4&=\tfrac15+\tfrac4{35}p+\tfrac4{105}p^2+\tfrac{16}{35}s.
 \nonumber
\end{align}
Only differences of the higher moments will be needed. One way to
evaluate \eqref{coef} by hand is to replace $D^{-j-1/2}$ by
\[
 \sum_{k=0}^{\lfloor(m-2j)/2\rfloor}
 \frac{(j+1/2)^{\overline k}}{k!}
 \left(\tfrac p2u^2+\tfrac q3u^3\right)^k ,
\]
where $a^{\overline k}=a(a+1)\cdots(a+k-1)$ and the empty product is one.
For example, to compute $M_3$ the
$j=0$ term uses $[u^3]D^{-1/2}=q/6$, while the $j=1$ term uses
$[u]BD^{-3/2}=r$. The formal proof independently computes the moments
by integrating monomials after diagonalizing $A$.

\newpage
\sect{Elimination and the sharp cutoff}
\begin{proof}[Proof of Theorem~\ref{main}]
Let the primed state have the same moments through order nine.
Equation \eqref{first} fixes $p'=p$, $s'=s$ and
$q'-q=-21\delta/4$, where $\delta=r'-r$. If $\delta=0$, all four
invariants agree. Otherwise write $\Delta_m=M'_m-M_m$.
Successive substitution in \eqref{coef} gives
\[
 \Delta_5=\tfrac{32}{231}(p-11/2)\delta,\qquad
 \left.\Delta_7\right|_{p=11/2}=-\tfrac{256}{429}(s-1)\delta .
\]
Thus $p=11/2$ and $s=1$. At these values, putting
$K=q+21r/4$ and $T=r+r'$, we get
\begin{align*}
 \Delta_6/\delta&=\tfrac{128}{1001}K-\tfrac{2048}{3003}T,\\
 \Delta_8/\delta&=\tfrac{19456}{21879}K-\tfrac{40960}{7293}T.
\end{align*}
The two rows impose $K=(16/3)T$ and $K=(120/19)T$, hence $K=T=0$.
In particular $r'=-r\ne0$. Finally
\begin{equation}\label{ninth}
 M_9=\tfrac{32768}{46189}r(r^2-1),\qquad M'_9=-M_9,
\end{equation}
so $r=\pm1$.

To pass to orbits, set $\gamma=b+\ii c$, $\eta=d+\ii e$ and
$u=|\gamma|^2$, $v=|\eta|^2$, $w=\Re(\bar\eta\gamma^2)$.
Multiplying out \eqref{mat} gives
\[
 r=2a,\quad s=4a^2+u,\quad p=6a^2+2u+2v,\quad
 q=6a^3+3au+3w-6av .
\]
Thus the four invariants determine $a,u,v,w$, the orbit parameters
of \cite[Lemma A.2]{cwz}. A rotation acts with weights one and two on
$\gamma,\eta$ and reflection conjugates both. If $\gamma\ne0$, rotate
it to be positive real. Then $|\eta|$ and $\Re\eta$ are known. The two
choices for its imaginary part differ by reflection. When $\gamma=0$,
rotate $\eta$ to be nonnegative real. This proves congruence when
the invariants agree.

In the other case $u=s-r^2=0$, $a=\pm1/2$, and $v=2$.
The two representatives are precisely $F_+$ and $F_-$. Their laws
agree by Lemma~\ref{rec}, while orthogonal substitutions preserve area.
Each polar orbit stays in the affine space. These observations also
prove the converse and the asserted disjoint union. The pointwise conclusion
agrees with the formulation in $L^p$ for $1<p<\infty$ in \cite{cwz}.
Every state considered here is continuous, and every nonempty open
patch of the sphere has positive area. Hence almost-everywhere equality
of two such states implies pointwise equality.

For sharpness at $\alpha=1$ take the two coefficient tuples
\[
 (a,b,c,d,e)=(\pm\tfrac14,\tfrac{\sqrt3}2,0,\mp\tfrac14,\tfrac{\sqrt7}2).
\]
They have $p=11/2$, $s=1$, $r=\pm1/2$, $q=-21r/4$.
All the preceding differences through order eight vanish. Formula
\eqref{ninth} separates the laws. Multiplication by $\alpha$ preserves
this example for any nonzero $\alpha$.
\end{proof}

\noindent\textbf{Which other laws are symmetric?}
For $\alpha=1$ the matrix of $Sf$ is $-RAR$. This keeps $p,s$
and reverses $q,r$. Outside the exceptional orbits the law is symmetric
exactly when $q=r=0$. Indeed, if the law is symmetric, $Sf$ belongs to
$\HH_f$ by Theorem~\ref{main}, so the two signed invariants vanish.
Conversely their vanishing makes all four invariants agree, which
implies polar congruence. For other nonzero $\alpha$ apply the same
test to $f/\alpha$. Thus a symmetric law alone does not force two orbits.

\newpage
\sect{Reflection of the velocity field across the equator}

The rotating Euler equation in vorticity form
\cite[\S\S2.2--2.4]{cwz} uses a zero-mean stream function $P$,
velocity $v=x\times\nabla P$ and absolute vorticity
$\zeta=\Delta P+2\omega z$. Reflection across the equator acts by
\begin{equation}\label{flow}
 P^*(x)=-P(Rx),\qquad \zeta^*(x)=-\zeta(Rx),\qquad v^*(x)=R\,v(Rx).
\end{equation}
Indeed, the spherical Laplacian commutes with $R$ and $z\circ R=-z$.
For any orthogonal $L$, $(Lu)\times(Lv)=(\det L)L(u\times v)$, giving
the third identity. Thus $\partial_t\zeta^*+v^*\cdot\nabla\zeta^*$
is the negative of the original transport expression composed with
$R$. This is the symmetry $(t,\lambda,\mu,\psi)\mapsto(t,\lambda,-\mu,-\psi)$
of \cite{bp,cp} with $\mu=z$. It preserves the rotation rate.

\begin{cor}\label{steady}
For $\omega\ne0$ take $P_\pm=-(\omega/2)F_\pm$. These steady flows
are related by \eqref{flow}. They have equal kinetic energies, identical
degree-one projections of absolute vorticity, and equal
$\int\Phi(\zeta)\dd\sigma$ for every Borel $\Phi$ for which the
integrals exist. Their scalar vorticities and stream functions lie
in different $\OO(3)$-orbits under unsigned composition.
\end{cor}
\begin{proof}
Since $\Delta z=-2z$ and $\Delta W=-6W$, we obtain
$\zeta_\pm=3\omega F_\pm=-6P_\pm$, so $v_\pm\cdot\nabla\zeta_\pm=0$.
Equation \eqref{twoways} gives $P_-=SP_+$ and
$v_-(x)=R\,v_+(Rx)=-v_+(-x)$. Hence the integrals of $|v|^2/2$
agree. Both degree-one projections are $3\omega z$. The scalar claims
follow from Theorem~\ref{main}.
\end{proof}
No $L$ fixing $e_3$ pushes one velocity to the other. The pushed
stream function is $(\det L)P_+\circ L^{-1}$ by the cross-product
rule and zero mean. For $\det L=1$ the scalar obstruction applies,
and for $\det L=-1$ the linear term would have the wrong sign.
For arbitrary $\alpha\ne0$ the two profiles travel at speed
$\alpha/3-\omega$ \cite[(2.27)]{cwz}. Their common azimuthal rotation
commutes with $R$, so the mirror relation persists at each time.

\begin{center}
\begin{tikzpicture}[x=2.76cm,y=0.93cm, line join=round]
\foreach \sg/\dx/\lab/\col in {1/0/{F_+}/ink,-1/2.65/{F_-}/warm}{
\begin{scope}[shift={(\dx,0)}]
\draw[gray!45] (-1,-2) rectangle (1,2);
\fill[\col!10] plot[domain=-1:1,samples=60] (\x,{\x+\sg*(1.5*(\x)^2-.5)+sqrt(2)*(1-(\x)^2)})
 -- plot[domain=1:-1,samples=60] (\x,{\x+\sg*(1.5*(\x)^2-.5)-sqrt(2)*(1-(\x)^2)}) -- cycle;
\draw[gray!55] (-1,0) -- (1,0) (0,-2)--(0,2);
\foreach \v in {-1,1}{\draw[\col,thick] plot[domain=-1:1,samples=65] (\x,{\x+\sg*(1.5*(\x)^2-.5)+\v*sqrt(2)*(1-(\x)^2)});}
\foreach \t in {-1,0,1}\node[below,font=\footnotesize] at (\t,-2) {$\t$};
\foreach \t in {-2,2}\node[left,font=\footnotesize] at (-1,\t) {$\t$};
\node[above,font=\small,text=\col] at (0,2) {$\lab$};
\node[below right,font=\small] at (1,-2) {$z$};
\end{scope}}
\fill[ink] (1,2) circle(1.7pt);
\fill[warm] ({2.65+3-2*sqrt(2)},2) circle(1.7pt);
\end{tikzpicture}
\end{center}
\vspace{-6pt}
{\small\noindent\textbf{Figure 1.} The intervals of values at height $z$ transform by
$(z,F)\mapsto(-z,-F)$. The level $2$ occurs at a pole for $F_+$, and
at $z=3-2\sqrt2$ at two longitudes for $F_-$. The recurrence establishes
equality of the area distributions.\par}

With $D_{ij}=x_j\partial_i-x_i\partial_j$, expansion gives
\[
 \sum_{i<j}D_{ij}^2=|x|^2\Delta_{\R^3}-(x\cdot\nabla)^2-x\cdot\nabla,\qquad
 \sum_{i<j}(D_{ij}P)^2=|x\times\nabla P|^2.
\]
The first operator is the spherical Laplacian by polar coordinates.
Lean checks the stationary equation in this polynomial model. The integration
lemmas adapt material from the coordinator's Gichev-GCD library.

\newpage
\sect{Scope and formal verification}
\small
The Lean 4.37.1 project uses Mathlib v4.37.1. The five coefficients in
\eqref{mat} encode the harmonics of \cite[(6.1)]{cwz}. One predicate
uses linear isometries fixing $e_3$, another compares spherical areas
of strict superlevel sets at every real threshold. The signed reflection
in \eqref{signed} is a separate operation.

\begin{center}
\small\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}p{.63\linewidth}p{.325\linewidth}@{}}
\toprule
Claim or identification & Verification \\
\midrule
Exceptional pair, comparison with $G$, noncongruence & Lean and Comparator \\
Classification, disjointness and cutoff nine & Lean and Comparator \\
Signed classification, law criterion, obstruction and reflected scalar and velocity identities & Lean and Comparator \\
Sharpness through order eight at $\alpha=1$ & Lean and Comparator \\
Scaling the sharpness example to $\alpha\ne0$ & Paper \\
Recurrence and moments through order nine & Lean, internal lemmas \\
Closed moments, \eqref{coef} and the test $q=r=0$ & Paper \\
Stationary polynomial identities, energy, first modes,
laws, Casimirs and antipodal velocity & Lean and Comparator \\
Geometric interpretation of the operators, general pushforward rule and time-dependent symmetry & Paper \\
\bottomrule
\end{tabular}
\end{center}

\noindent The audit allows only propositional extensionality, classical choice
and quotient soundness. Comparator checks 28 statements against a separate
Mathlib specification. It rejects a shifted level, a pole swap and the
removal of the minus sign from \eqref{signed}. The checks used local
exports on macOS without sandboxing.

\subsection*{Reproduction}
The separate verification package contains the Lean project, statements,
logs and exact checks. From the project root run
\mbox{\code{bash check.sh -{}-reports}} to inspect the saved reports
and \mbox{\code{python3 -B exact/run.py}} for the rational calculations.
 See the accompanying README for a fresh build.

\paragraph{Methodology and contact.}
AI assistants developed the proofs, wrote the manuscript and Lean code,
and ran the checks. The coordinator selected the problem and has not
verified the proofs. There has been no independent human review.

\smallskip
\noindent\emph{Project coordination and correspondence:} Artur Arslanov
(\href{https://github.com/arturfse}{\texttt{github.com/arturfse}})


\begin{thebibliography}{6}\footnotesize
\setlength{\itemsep}{1pt}
\bibitem{bp} A. Bihlo and R. O. Popovych.
\emph{Lie symmetries and exact solutions of the barotropic vorticity equation}.
\doi{10.1063/1.3269919}{J. Math. Phys. \textbf{50} (2009), 123102}. \arx{0902.4099v3}.
\bibitem{cp} E. Dos Santos Cardoso-Bihlo and R. O. Popovych.
\emph{Complete point symmetry group of the barotropic vorticity equation on a rotating sphere}.
\doi{10.1007/s10665-012-9589-2}{J. Engrg. Math. \textbf{82} (2013), 31--38}. \arx{1206.6919v4}.
\bibitem{cwz} D. Cao, G. Wang and B. Zuo.
\emph{Stability of degree-2 Rossby--Haurwitz waves}.
\doi{10.1007/s00205-026-02266-5}{Arch. Ration. Mech. Anal. \textbf{251} (2027), Art. 2}.
Online 9 December 2026. All numbering refers to \arx{2305.03279v4}.
\bibitem{cg} A. Constantin and P. Germain.
\emph{Stratospheric planetary flows from the perspective of the Euler equation on a rotating sphere}.
\doi{10.1007/s00205-022-01791-3}{Arch. Ration. Mech. Anal. \textbf{245} (2022), 587--644}.
\bibitem{dm} M. G. Delgadino and L. Melzi.
\emph{Quantitative stability of the Rossby--Haurwitz waves of degree two for the Euler equation on $S^2$}.
\arx{2509.16156}.
\bibitem{cw} D. Cao and G. Wang.
\emph{On Arnold-type stability theorems for the Euler equation on a sphere}.
\arx{2407.06752v2}.
\end{thebibliography}
\end{document}